\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Leafwise contraction fields without attracting equilibria},
 pdfauthor={Nuutti Kuosa},pdfsubject={Foliations and holonomy},
 pdfkeywords={foliation, linear holonomy, contraction, Lyapunov function}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathcal F}
\newcommand{\K}{\mathcal C}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{d_{\F}}
\newcommand{\grad}{\nabla_{\F}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Crit}{Crit}
\title{Leafwise contraction fields\\without attracting equilibria}
\author{Nuutti Kuosa}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let a closed manifold carry a smooth regular foliation of positive
dimension and codimension. We construct a smooth Riemannian metric
extending any prescribed smooth leafwise metric. The vectors measuring
infinitesimal contraction of normal lengths generate a cone in each
leaf tangent space. A single smooth function increases strictly
between the endpoints of every nonconstant trajectory segment of
this cone. No point attracts a neighborhood in its leaf, and all
periodic trajectories are constant. The construction preserves a
prescribed holonomy-invariant transverse conformal class.
In codimension one we interpret a sink in Question D.1.1 of
Bonatti, Langevin and Possani as an attracting equilibrium.
Under this interpretation the conclusion holds without weak
hyperbolicity. The construction permits nonisolated zeros and
does not exclude attraction to a compact set. On a nonempty closed
manifold it produces an open set of equilibria, although the full
zero set can occupy an arbitrarily small fraction of every plaque
in a prescribed finite family of boxes. We also give a finite differentiability
version and a smooth extension to noncompact manifolds.
\end{abstract}

\section{The question and the result}\label{sec:question}

In Question D.1.1 of Langevin's list \cite{Langevin}, Bonatti,
Langevin and Possani ask whether a foliation that is weakly
hyperbolic for some Riemannian metric admits a metric for which the
vector field of infinitesimal contraction has no sink. Hurder repeats the question
in \cite[Problem 4.4]{Hurder}. Weak hyperbolicity there gives a
logarithmic upper bound on the leafwise length needed to separate
nearby plaques by a fixed amount, using local projections in both
directions. The question concerns the dynamics of a tangent vector
field. The two problem lists leave the term \emph{sink} undefined.
They call the no-sink condition \emph{strong hyperbolicity}.
The next question asks whether strong hyperbolicity yields a
Markov partition \cite[Question D.1.2]{Langevin},
\cite[Problem 4.5]{Hurder}. We draw no conclusion about such
partitions.

We call an equilibrium attracting if all points of some open
neighborhood in its leaf converge to it in forward time. This
includes hyperbolic sinks and all asymptotically stable equilibria,
even degenerate ones. We impose no separate stability requirement.
The holomorphic model cited by both problem lists discusses
attracting singular points \cite[\S IV(ii), p.~134]{BLM}. Here the
foliation is regular, and the equilibria are zeros of a field
tangent to its leaves. In the holomorphic setting Rebelo
\cite[Lemma~2.7 and Remark~4.5]{Rebelo} distinguishes sinks of the
auxiliary dynamics at regular points of the foliation from sinks
at singularities of the foliation itself. This usage motivates
our pointwise interpretation. We do not address singularities
of the foliation itself.

\paragraph{Scope of the result.}
With this reading of a sink, the conclusion holds for every regular
foliation in our smooth setting. On a nonempty closed manifold our construction
produces open sets of zeros. Inside them all the contraction vectors
vanish, so there is no preferred direction of continued motion.
The theorem gives no assurance that the zeros are isolated or that
a proper compact invariant set cannot attract a neighborhood in its
leaf. Remark~\ref{rem:plateau}
explains the distinction on compact leaves. The geometric point is that
the same metric gives a common increasing function for all normal
directions while controlling the size of the zero set on every
plaque of the chosen boxes.

\subsection{Contraction in a normal direction}

Let $M$ be a smooth manifold without boundary and $\F$ a regular
foliation of leaf dimension $d\ge1$ and codimension $q\ge1$.
Write $Q=TM/T\F$ and fix a metric $b$ on $T\F$. We use $b$ for
leafwise gradients, denoted by $\grad$, and for lengths of tangent
vectors in the leaves. Let $G$ be a metric on $Q$ with continuous
coefficients and continuous first plaque derivatives in transverse
frames. For the contraction field both lists refer to
Bonatti, Langevin and Moussu \cite{BLM} (reference~6 in
\cite{Langevin} and reference~38 in \cite{Hurder}).
The passages cited above give no explicit formula. We define
the field directly from the infinitesimal change of normal
length under linear holonomy.

In a foliated chart $(p,t)$ the plaques are given by $t=\mathrm{const}$.
The differential $dt$ identifies $Q$ with the transverse coordinate
space. Extend $0\ne u\in Q_x$ along a plaque by keeping its components
constant in this identification. This is linear holonomy transport.
Define $B^G_u(x)\in T_x\F$ by
\begin{equation}\label{eq:B}
 b(B^G_u,v)=-\partial_v\log |u|_G
          =-\frac{\partial_v G(u,u)}{2G(u,u)},\qquad v\in T_x\F.
\end{equation}
To see the length interpretation, vary a plaque along a transverse
curve $t(a)$ with $t'(0)=u$. The variation of $(p,t(a))$ at $a=0$
has normal component of length $|u|_{G(p,t(0))}$. A change of the
matching points in the $p$ variable adds only a tangent component.
Thus \eqref{eq:B} measures the negative logarithmic derivative of
this first-order separation as one moves along the plaque.

The transverse change of coordinates is locally $t'=\tau(t)$.
Since $D\tau(t)$ is constant along the plaque, \eqref{eq:B} is
intrinsic. It depends only on the line spanned by $u$. Its sign
is chosen so that a decrease in normal length gives a positive
pairing. In particular,
\begin{equation}\label{eq:shift}
 B^{e^{-2a}G}_u=B^G_u+\grad a .
\end{equation}

For $q=1$ the vector is independent of the normal direction.
In a transverse coordinate with $G=\rho^2dt^2$ it is
$-\grad\log\rho$.
The same is true if the conformal class of $G$ is preserved by linear
holonomy. In general the question does not specify how to combine
different contraction rates. For instance, for curves with coordinate
$p$ and $G=\operatorname{diag}(e^{-2p},e^{2p})$, the two coordinate
directions give opposite vectors. We keep all the directions and form
the closed convex cone
\begin{equation}\label{eq:cone}
 \K_x(G)=\overline{\left\{\sum_{j=1}^k a_j B^G_{u_j}(x)
       \ \middle|\ k\ge1,\ a_j\ge0,\ 0\ne u_j\in Q_x\right\}}
       \ \subset T_x\F .
\end{equation}
The closure is taken in the individual vector space at $x$.
If $(e_i)_{i=1}^q$ is $G_x$-orthonormal, the trace identity gives
\begin{equation}\label{eq:trace}
 X_{\rm vol}(x)=\frac{1}{q}\sum_{i=1}^q B^G_{e_i}(x)
       =-\frac1q\grad\log\sqrt{\det G}(x).
\end{equation}
Here the matrix is in transverse coordinates and the vectors $e_i$
are transported as in \eqref{eq:B} before differentiation. Thus the
cone includes both the normalized and the unnormalized logarithmic
volume contraction fields.

A trajectory of $\K(G)$ is a locally absolutely continuous curve in a
leaf with $\dot\gamma(s)\in\K_{\gamma(s)}(G)$ almost everywhere.
There is no uniform bound on the coefficients in \eqref{eq:cone}.
All leaf neighborhoods and convergence in a leaf refer to its
intrinsic topology.

\subsection{Main theorem}

A closed product box in a foliated chart means the inverse image of
a product of closed Euclidean balls of positive radii compactly
contained in the chart image. Its plaques include their boundaries.
We denote $d$-dimensional volume for $b$ by $\vol_b$.
In the finite regularity case the underlying manifold is still smooth.
The foliated charts and the data need only have the regularity
specified below.

\begin{theorem}\label{th:main}
Let $M$ be closed. Suppose that the foliated charts are jointly
$C^r$, where $r$ is an integer at least two or $r=\infty$, and that
$b$ is $C^{r-1}$. Fix a finite family of closed product boxes
(possibly empty), $\eta>0$ and, optionally, a $C^{r-1}$ transverse
conformal class preserved by linear holonomy. There exist a
$C^{r-1}$ Riemannian metric on $M$
extending $b$, with quotient metric $G$, and a function
$g\in C^r(M)$ satisfying all the following conditions simultaneously.
\begin{enumerate}
\item For every $x$ and $v\in\K_x(G)$,
\begin{equation}\label{eq:angle}
 \dd g(v)\ge \tfrac13|\grad g(x)|\,|v|,\qquad
 \grad g(x)=0\ \Longrightarrow\ v=0 .
\end{equation}
In particular $g$ increases strictly between the endpoints of
every nonconstant trajectory segment.
\item For every point $z$ of any leaf and every open neighborhood
$U$ of $z$ in that leaf, some $y\in U\setminus\{z\}$ has the
following property. No trajectory on $[0,\infty)$ starting at
$y$ converges to $z$. All periodic trajectories are constant.
The same conclusions hold for the opposite cone, with $-g$ in
place of $g$.
\item If a conformal class was prescribed, $G$ belongs to that class.
\item The common zero set $Z=\{\grad g=0\}$ satisfies
\begin{equation}\label{eq:small}
 \vol_b(Z\cap P)<\eta\,\vol_b(P)
 \quad\text{for every plaque $P$ of those boxes}.
\end{equation}
For every $x$ and every $0\ne u\in Q_x$, each of $B^G_u(x)$ and
$X_{\rm vol}(x)$ vanishes exactly when $x\in Z$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:sink}
Every smooth regular foliation of codimension one on a closed
manifold admits a smooth metric for which the length contraction
field has no attracting equilibrium in any leaf. The same holds in
any codimension for the common length contraction field in a
prescribed smooth holonomy-invariant transverse conformal class.
In all codimensions, given a smooth leafwise metric $b$,
there exists a smooth ambient metric extending $b$, with quotient
metric $G$, such that every smooth field $X$ satisfying
$X(x)\in\K_x(G)$ for all $x$ has no attracting equilibrium in any
leaf. One may require $G$ to belong to the prescribed class when
such a class is given.
\end{corollary}

\begin{proof}
Every integral curve of any such field is a trajectory of the cone.
An attracting equilibrium would contradict part~2 of
Theorem~\ref{th:main}. The smooth case gives a smooth ambient metric.
The trajectory statement in part~2 applies also to all forward
solutions of a continuous selection of the cone, without requiring
uniqueness.
\end{proof}

Taking the boxes to cover $M$ and $\eta<1$ ensures that every leaf
contains a point at which all the contraction vectors are nonzero.
The estimate concerns the chosen boxes and need not hold on
arbitrarily small subboxes for the same metric.

In particular, under the attracting-equilibrium interpretation,
the implication in Question D.1.1 holds in codimension one. Its
converse fails. On the flat torus foliated by parallel circles the
contraction field vanishes identically and nearby leaves remain at
constant distance. In fact for any smooth metric, one may match
each point to the point with the same leaf coordinate on the nearby
parallel plaque. The length of this transverse segment is at most
a fixed constant times the transverse coordinate difference, by
compactness. The nearest local projection is at least as close in
either direction, and the same bound holds along any path because
the transverse coordinate is constant on each leaf. Thus this
foliation cannot satisfy the separation condition for any metric.

The companion manuscripts study a different requirement, the exclusion
of nonempty proper compact invariant sets attracting a neighborhood in
a leaf. Under weak hyperbolicity, \cite{KuosaII} proves this for
transversely conformal foliations, including codimension one, and
gives counterexamples for $X_{\rm vol}$ in every codimension at least
two without conformality. The projective plane suspensions treated in
\cite{KuosaIII} provide further positive cases for $X_{\rm vol}$.
These results concern the choice of a metric. The metrics obtained
by the different constructions need not agree.

\subsection{Method and related work}

For the normal distribution of an ambient metric we use the
convention $\mathrm{II}(U,U)=(\nabla_U U)^{T\F}$, with orthogonal
projection onto $T\F$. For the orthogonal lift $U$ of a transported
normal $u$ we have $B_u^G=\mathrm{II}(U,U)/|u|_G^2$.
Indeed, for any leafwise field $V$, the bracket $[V,U]$ is leafwise.
The Koszul formula gives
$2\langle\nabla_U U,V\rangle=-V\langle U,U\rangle$.
Thus \eqref{eq:shift} also follows from the metric change formula of
Rovenski and Wolak \cite[formula (8)]{RW}. The trace in
\eqref{eq:trace} is related to the Reeb class of the foliation
\cite[formula (1)]{AB}. For the codimension-one logarithmic
holonomy formula see also Ghys \cite[\S2]{Ghys}.

Latour \cite[p.~166]{Latour} takes a closed one-form vanishing near
the critical points of a Morse function and adds a large multiple of
the differential of that function to obtain a common pseudo-gradient.
Related local perturbations for families of closed one-forms occur
in \cite[Lemma~2.12 and Proposition~2.13]{Pellegrini}.
Here every direction must come from the same quadratic form on $Q$.
There is also a dynamical obstruction to simply using a Morse function.
Its strict maxima could become attracting equilibria.
Bertelson and Meigniez \cite[Proposition~4.17]{BM} cancel
leafwise extrema in a taut codimension-one setting with boundary
and hypotheses on how leaves meet it. Here the manifold may be
closed. We allow flat extrema and rule out strict ones.

In another special setting, Canales Gonz\'alez
\cite[Theorem~3.4]{CG} obtains positive normal curvature for a
foliation by Riemann surfaces on a compact three-manifold without
a transverse invariant measure. In that case the negative log
normal length is strictly subharmonic along plaques for the
corresponding leaf metric. Its gradient has positive divergence, which already excludes point attractors
by leafwise volume comparison. Our construction allows compact
leaves and does not require a sign for the divergence.

We first find a function $f$ for which the critical radii and values
on each plaque form null sets. The radii allow us to make an initial
normal metric leafwise parallel near the critical set. The values
allow us to flatten $f$ there without creating strict leafwise
extrema. A change of scale as in \eqref{eq:shift} then gives
\eqref{eq:angle}. The flattening must take the transverse parameter
into account. For example, on the two-torus with circular leaves
$t=\mathrm{const}$, the critical values of
$f(p,t)=\cos p+2\cos t$ on each leaf form a two-point set, but their
union is the entire range $[-3,3]$. A scalar function whose derivative
vanishes on that union would make its composition with $f$ constant.

\section{Critical sets and a normal metric}\label{sec:initial}

Choose finitely many foliated charts whose images contain the boxes
$|p|\le2$, $|t|\le2$ and for which the smaller boxes
$|p|<1$, $|t|<1$ cover $M$. Add the prescribed boxes of the theorem
to the finite list, rescaling coordinates in each additional chart.
Whenever cutoffs inside a box are needed, the covering subfamily
suffices. For a function $f$ put $C=\Crit_{\F}(f)=\{\dd f=0\}$.
In an individual box write
\[
 C_t(f)=\{p:|p|\le2,\ \partial_p f(p,t)=0\},\qquad |t|\le2 .
\]

Write $\mathcal H^1$ for one-dimensional Hausdorff measure in
the plaque coordinates $\R^d$.

\begin{lemma}\label{lem:baire}
There is an $f\in C^r(M)$ such that $\mathcal H^1(C_t(f))=0$
for every box and every $t$. In particular, both
$\{|p|:p\in C_t(f)\}$ and $f(C_t(f),t)$ have Lebesgue measure zero.
\end{lemma}

For smooth foliations, Bertelson
\cite[Proposition~3.20 in the preprint]{Bertelson}
obtains the stronger generic conclusion that the critical points on
each leaf are isolated in the leaf topology. We give an elementary
argument that also covers finite $r$.

\begin{proof}
Fix one box and an integer $k\ge1$. Require that for every $t$
the set $C_t(f)$ admit a finite cover by open balls with sum of
diameters less than $1/k$. The cover may depend on $t$.
This condition is open. Indeed, suppose $f_j\to f$ in $C^r$ and the
condition fails for $f_j$ at $t_j$. Pass to a subsequence with
$t_j\to t_*$. If the condition holds for $f$, fix a good open cover at $t_*$.
Should it miss points of $C_{t_j}(f_j)$ for infinitely many $j$,
those points would have a subsequential limit outside the cover.
Uniform convergence of the first derivatives puts that limit in
$C_{t_*}(f)$, a contradiction.

To prove density let $F$ be the coordinate expression of the given
function. Choose a smooth cutoff $\beta$ in the chart image, compactly
supported and equal to one on a neighborhood of the closed box.
On $\supp\beta$ approximate $F$ by a polynomial $P$ together with
derivatives up to order $r$ for finite $r$, or to the finite order
specified by a neighborhood for $r=\infty$. For example, multiply
$F$ by a larger cutoff, extend by zero, convolve with a Gaussian
and approximate the resulting entire function by its Taylor
polynomials on compact sets. Choose $2s>\deg P$ with $s\ge1$ and put
\[
 P_a(p,t)=P(p,t)+a\sum_{j=1}^d p_j^{2s},\qquad a\ne0 .
\]
Replacing $F$ by $F+\beta(P_a-F)$ changes the global function
arbitrarily little if the approximation is close and then $|a|$ is
small. The change has compact support in the chart.

For fixed $t$, each equation $\partial_{p_j}P_a=0$ expresses
$p_j^{2s-1}$ as a polynomial of strictly smaller total degree in $p$.
On the common zero set, repeated substitution therefore expresses
the restriction of any polynomial as a linear combination of at most
$(2s-1)^d$ monomials, with all exponents below $2s-1$. Polynomials
interpolate arbitrary data on any finite set of distinct points.
Hence there are at most $(2s-1)^d$ common zeros. This works
simultaneously for all $t$ and proves density.

Apply the Baire category theorem in $C^r(M)$ to all boxes and all $k$.
Each diameter in the cover is itself less than $1/k$. This proves
the Hausdorff measure assertion. The two maps $p\mapsto |p|$ and
$p\mapsto f(p,t)$ are Lipschitz on the closed plaque.
\end{proof}

We will use the following elementary observation twice. Write $E_t$
for the section of a set $E$ at transverse parameter $t$.

\begin{lemma}\label{lem:tube}
Let $E\subset\R^q\times\R^m$ be compact, with every $E_t$ of
$m$-dimensional Lebesgue measure zero. For the open $\rho$-neighborhood
$E^\rho$ one has
$\sup_t |(E^\rho)_t|\to0$ as $\rho\downarrow0$.
\end{lemma}

\begin{proof}
Otherwise take $\rho_j\downarrow0$ and $t_j$ with section volumes
bounded below by a positive constant. Each $t_j$ lies within
$\rho_j$ of the compact projection of $E$. Pass to $t_j\to t_*$. An open set of arbitrarily small measure
containing $E_{t_*}$ eventually contains all $(E^{\rho_j})_{t_j}$.
Indeed, a sequence of points outside that open set in the latter
sections would have a subsequential limit in $E_{t_*}$ outside the
open set.
\end{proof}

\begin{lemma}\label{lem:metric}
There are a $C^{r-1}$ metric $G_0$ on $Q$ and an open neighborhood
$W$ of $C$ such that $B^{G_0}_u=0$ on $W$ for every normal direction.
The neighborhood may be chosen so that
$\vol_b(W\cap P)<\eta\,\vol_b(P)$ on all prescribed plaques.
The metric may be taken in the prescribed conformal class when
one is given. There are also finitely many $C^r$ cutoffs
$0\le\chi_i\le1$, each compactly supported in the interior of a
covering box, such that the interiors of $\{\chi_i=1\}$ cover $C$
and $\dd\chi_i=0$ on $W$ for every $i$.
\end{lemma}

\begin{proof}
Fix $x\in C$ in a smaller covering box. By
Lemma~\ref{lem:baire} there is a radius $1<\rho<2$ such that
the sphere $|p|=\rho$ misses $C$ on the plaque $t=t(x)$.
Here the center is the chart origin in the $p$ variables.
By compactness, for small $\alpha,\nu>0$ the closed region
\[
 \rho-\alpha\le |p|\le\rho+\alpha,\qquad
 |t-t(x)|\le\nu
\]
misses $C$, with $1<\rho-\alpha<\rho+\alpha<2$ and $|t(x)|+\nu<2$.
Multiply a radial cutoff dropping from one to zero across this
annulus by a transverse cutoff supported in $|t-t(x)|<\nu$ and
equal to one near $t(x)$. The product is one near $x$ and its
leafwise differential has support disjoint from $C$.

Finitely many such $C^r$ cutoffs $0\le\chi_i\le1$ have interiors
of their one-sets covering $C$. The complement of these interiors
is compact and disjoint from $C$. Cover it by finitely many boxes
avoiding $C$ and take nonnegative $C^r$ cutoffs $\psi_j$ supported
compactly in the corresponding charts away from $C$, positive on
these boxes. The sum of all coefficients is everywhere positive. In each chart choose a
positive quadratic form $H_i(t_i)$ in the transverse coordinates,
independent of the leaf variable, and set
\begin{equation}\label{eq:G0}
 G_0=\sum_i\chi_i\,dt_i^{\mathsf T}H_i(t_i)\,dt_i+
     \sum_j\psi_j\,dt_j^{\mathsf T}H_j(t_j)\,dt_j .
\end{equation}
All terms extend by zero outside their charts. One can use the
identity matrices throughout. To keep a given conformal class,
choose in each chart a $C^{r-1}$ representative on its central
transversal, for example by normalizing the determinant to one.
Extend its matrix constantly along each plaque. Invariance of the
class under linear holonomy ensures that every summand with positive
coefficient represents that class at the point in question. Thus
their sum does too.

In any foliated chart the transverse change-of-frame matrices
depend locally only on $t$. Consequently both the coefficients of
$G_0$ and their first plaque derivatives are $C^{r-1}$.
Initially let
\[
 W=M\setminus\left(\bigcup_i\supp\dd\chi_i\ \cup\
                         \bigcup_j\supp\psi_j\right).
\]
This is an open neighborhood of $C$. All $\dd\chi_i$ and all
$\psi_j$ vanish on $W$, so $G_0$ is parallel along plaques there.

Finally, in each prescribed closed box the sections of $C$ have
zero $d$-volume by Lemma~\ref{lem:baire}. The density of $b$ in
plaque coordinates has uniform positive lower and finite upper
bounds on the box. Lemma~\ref{lem:tube} gives a relatively open
neighborhood of the part of $C$ in that box with the required
volume bound on every plaque. Remove from $W$ the compact complement
of this neighborhood in each of the finitely many closed boxes.
\end{proof}

\section{Flattening the critical values}\label{sec:flatten}

We need to flatten $f$ near $C$ while leaving it unchanged outside
$W$. A cutoff interpolating between these two requirements could
introduce new strict extrema. We control its derivative by averaging
in the value variable on the region where the cutoff changes.

\begin{lemma}\label{lem:flat}
For $f$, $C$ and $W$ as above there is a $g\in C^r(M)$ equal to
$f$ on a neighborhood of $M\setminus W$, with $\dd g=0$ on a
neighborhood of $C$, and with no strict local maximum or minimum
on any leaf.
\end{lemma}

\begin{proof}
On $M\setminus C$ put
\[
 Y=\frac{\grad f}{|\grad f|^2},\qquad Yf=1 .
\]
Choose a smooth $0\le\chi\le1$ with compact support
$\supp\chi\subset W$ and equal to one near $C$. The compact set $D=\supp\dd\chi$ lies in $W\setminus C$.
Choose a smooth $\delta\ge0$ vanishing near $C$, equal to a constant
$\delta_0>0$ near $D$, and satisfying $|Y\delta|\le1/2$ off $C$.
For this, scale down a fixed cutoff equal to one near $D$ and
supported away from $C$.

Let $\kappa$ be an even smooth probability density compactly
supported in $(-1,1)$. Choose $\varepsilon>0$ so small that
\begin{equation}\label{eq:budget}
 \varepsilon\bigl(\|\kappa'\|_1/\delta_0+\|Y\chi\|_\infty\bigr)<1/2 .
\end{equation}
We use the very same $N$ cutoffs $\chi_i$ as in \eqref{eq:G0}.
For each of them the compact set
\[
 S_i=\{(t_i(x),f(x)):x\in C\cap\supp\chi_i\}
\]
has null sections in the value variable by Lemma~\ref{lem:baire}.
By Lemma~\ref{lem:tube} we can choose smooth compactly supported
functions $0\le\theta_i(t,s)\le1$ equal to one near $S_i$, with
\[
 \sup_t\int_{\R}\theta_i(t,s)\,ds<\varepsilon/N .
\]
Indeed, it suffices to take their supports in sufficiently thin
neighborhoods of the $S_i$.

Define
\begin{equation}\label{eq:H}
 H(x,s)=s+\int_{-\infty}^s
 \left(\prod_i\bigl(1-\chi_i(x)\theta_i(t_i(x),u)\bigr)-1\right)du .
\end{equation}
The product $\chi_i\theta_i$ extends by zero off its chart. Thus
$H$ is $C^r$. Since $0\le1-\prod_i(1-a_i)\le\sum_i a_i$ for
$0\le a_i\le1$, we have
\[
 -\varepsilon\le H(x,s)-s\le0,\qquad 0\le H_s\le1 .
\]
For fixed $s$ we have $\dd^x H=0$ on $W$, because $\dd\chi_i=0$
there and the $t_i$ are transverse coordinates. Also $H_s=0$ on
a neighborhood of the graph of $f$ over $C$. In fact, at every
point of that graph some $\chi_i$ and its corresponding $\theta_i$
are both identically one nearby.

Now put
\begin{equation}\label{eq:J}
 J(x)=\int_{\R} H(x,f(x)+\delta(x)z)\kappa(z)\,dz,\qquad
 g=f+\chi(J-f).
\end{equation}
Evenness gives $\int z\kappa(z)\,dz=0$, so $|J-f|\le\varepsilon$.
Near $C$ we have $g(x)=H(x,f(x))$ and hence $\dd g=0$.
Outside $\supp\chi$ we have $g=f$. On $W\setminus C$,
\begin{equation}\label{eq:YJ}
 YJ=\int_{\R} H_s(x,f+\delta z)(1+zY\delta)\kappa(z)\,dz\ge0 .
\end{equation}
On $D$ the width is locally constant. Integrating by parts in $z$
after subtracting the identity function in the value variable gives
\[
 YJ-1=-\frac1{\delta_0}\int_{\R}
 \bigl(H(x,f+\delta_0z)-f-\delta_0z\bigr)\kappa'(z)\,dz .
\]
Thus $|YJ-1|\le\varepsilon\|\kappa'\|_1/\delta_0$ on $D$. It follows
from \eqref{eq:budget} that
\begin{equation}\label{eq:Yg}
 Yg=1-\chi+\chi YJ+(Y\chi)(J-f)\ge1/2\quad\text{on }D .
\end{equation}
On $(W\setminus C)\setminus D$ we have $Y\chi=0$, so that
$Yg=1-\chi+\chi YJ\ge0$. On $M\setminus W$ we have $Yg=1$.

The $C^{r-1}$ field $Y$ has a local flow since $r\ge2$.
Through each point outside $C$ there is a short regular integral
curve of $Y$ in the leaf, defined for positive and negative times.
Along it $g$ is nondecreasing. This rules out both types of strict
extremum there. Near $C$ the function is locally constant on plaques
of positive dimension.
\end{proof}

\section{One change of scale for all directions}\label{sec:scale}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Take $G_0,W,g$ from Lemmas~\ref{lem:metric} and~\ref{lem:flat}.
Write $h=|\grad g|$ and $B^0_u=B^{G_0}_u$. There is an $A\ge0$
such that
\begin{equation}\label{eq:bound}
 |B^0_u(x)|\le A h(x)\quad\text{for all }x,\quad 0\ne u\in Q_x .
\end{equation}
Indeed, on $W$ the left side is zero. On $M\setminus W$ we have
$h=|\grad f|>0$, and the $G_0$-unit sphere bundle over this compact
set is compact.

Fix $\lambda>2A$ and put $G=e^{-2\lambda g}G_0$. This preserves
the chosen conformal class. To realize the quotient metric, choose
a $C^{r-1}$ complement to $T\F$ using an auxiliary smooth metric.
Make the splitting orthogonal, use $b$ on $T\F$ and pull $G$ back
to the complement by the quotient map. This gives the required
ambient regularity. In transverse coordinates the first plaque
derivatives of $G$ are still $C^{r-1}$ by the construction of $G_0$.

By \eqref{eq:shift} and \eqref{eq:bound},
\begin{align*}
 B^G_u&=\lambda\grad g+B^0_u,\\
 \dd g(B^G_u)&\ge(\lambda-A)h^2,\qquad
 |B^G_u|\le(\lambda+A)h .
\end{align*}
If $h=0$ every generator vanishes. If $h>0$ the lower bound is
positive, also for the average \eqref{eq:trace}. Thus the individual
zero sets agree with $Z=\{h=0\}\subset W$, giving \eqref{eq:small}.
Since $(\lambda-A)/(\lambda+A)>1/3$, the triangle inequality gives
\eqref{eq:angle} for nonnegative sums. It passes to their limits in
each fiber. At a point of $Z$ the cone is exactly $\{0\}$.

Along a trajectory the chain rule gives $(g\circ\gamma)'\ge0$
almost everywhere, with strict inequality wherever the velocity
exists, belongs to the cone and is nonzero. On any nonconstant
segment this occurs on a set of positive measure by absolute
continuity. Hence the endpoint values strictly increase. In
particular, a periodic trajectory must be constant.

Finally, given $z$ and $U$, Lemma~\ref{lem:flat} provides
$y\in U\setminus\{z\}$ with $g(y)\ge g(z)$. A nonconstant trajectory
from $y$ eventually has $g$-value strictly greater than $g(z)$
and can never return to that level. A constant trajectory stays at
$y$. Neither can converge to $z$. Replacing $g$ by $-g$ and the cone
by its negative proves the assertion for the opposite sign, using
the absence of strict minima.
\end{proof}

\begin{remark}\label{rem:plateau}
On a nonempty closed manifold $f$ attains a maximum, so $C$ is
nonempty. Lemma~\ref{lem:flat} gives an open neighborhood of $C$
on which $\grad g=0$. By Theorem~\ref{th:main} it consists entirely
of equilibria. On any compact leaf $L$, the
maximum set of $g|_L$ consists of equilibria and is Lyapunov stable.
Indeed, the strict superlevel sets just below the maximum are
forward invariant and form a neighborhood basis of that set in $L$.

A plateau can even attract as a set. On the torus with circular
leaves and $b=dp^2$, take $G=e^{-2g(p)}dt^2$ where $g$ is constant
on two disjoint closed arcs of positive length, strictly increasing
with positive derivative on one intervening arc and strictly
decreasing with negative derivative on the other. Such a smooth
function is obtained by integrating two smooth bumps of opposite
sign and equal absolute integral. The field $g'(p)\partial_p$
has no point sink, but the upper plateau attracts a neighborhood
in each circle.

More generally, take the smooth case of Theorem~\ref{th:main} and a
compact leaf $L$ on which $g$ is nonconstant. By Sard's theorem
choose a regular value $a$ of $g|_L$ strictly between its minimum
and maximum. Put $D=\{x\in L:g(x)\ge a\}$. By parts~1 and~4,
\[
 \dd g(X_{\rm vol})\ge\tfrac13|\grad g|\,|X_{\rm vol}|>0
 \qquad\text{on }\partial_L D .
\]
Along the flow $\Phi_t$ of $X_{\rm vol}$,
$g$ is nondecreasing. Thus $\Phi_t(D)\subset\operatorname{int}_L D$
for every $t>0$. The nested compact sets $\Phi_t(D)$ have nonempty
intersection $K$ over $t\ge0$. Since every tail has the same
intersection, $K$ is invariant. Compactness puts $\Phi_t(D)$
eventually inside every neighborhood of $K$. Hence $K$ is a proper
compact set attracting the open neighborhood $\operatorname{int}_L D$.

The full zero set $Z\cap L$ also attracts each point of $L$ in the
pointwise sense. Indeed, $g$ converges along each forward orbit
since it is bounded and nondecreasing there. It is constant on the
invariant omega-limit set of that orbit, which must therefore lie
in $Z\cap L$ by strict increase on nonconstant trajectory segments.
Compactness then gives eventual membership in each neighborhood of
$Z\cap L$. This set contains the maxima, is fixed pointwise
and is proper because $g|_L$ is nonconstant. Thus it is itself
a compact attractor in the sense of \cite{KuosaII}, with basin
$L$. The regular level argument gives the additional uniform
trapping property for $K$. The two sets need not coincide.

If the prescribed boxes cover $M$ and $\eta<1$, part~4 makes $g$
nonconstant on every compact leaf. Even without that choice, a loop
in $L$ whose linear holonomy has absolute determinant different from
one suffices. Indeed, if $g$ were constant on $L$, then $X_{\rm vol}$
would vanish there by part~1, and \eqref{eq:trace} would force linear
holonomy along every loop in $L$ to preserve normal volume. Thus for
such a leaf no metric satisfying parts~1 and~4 can exclude compact
attracting sets for $X_{\rm vol}$. For this conclusion the
zero-set argument alone suffices, even with a $C^1$ function $g$
and a smooth field $X_{\rm vol}$.
\end{remark}

\section{Noncompact manifolds}\label{sec:open}

On a noncompact manifold two uniform choices in the proof may
fail. The width used for averaging may have to tend to zero, and
the scale factor in \eqref{eq:bound} may have to grow at infinity.
We make the first choice locally and the second on compact ranges
of the Lyapunov function.

\begin{theorem}\label{th:open}
Let $M$ be a second countable Hausdorff smooth manifold without
boundary, and let $\F$ and $b$ be smooth. All the conclusions of
Theorem~\ref{th:main} hold in the smooth category without compactness.
One can arrange that $g$ has compact superlevel sets, so that every
smooth vector field taking values in $\K(G)$ is forward complete.
If $b$ is the restriction of a complete Riemannian metric on $M$,
the constructed ambient metric can also be taken complete.
\end{theorem}

\begin{proof}
\emph{The initial function and metric.}
Choose a smooth $F\le0$ with compact superlevel sets. For example,
take an exhaustion by compact sets $L_j\subset\operatorname{int}L_{j+1}$
and smooth cutoffs $0\le\zeta_j\le1$ equal to one on $L_j$ and
supported in $L_{j+1}$. Then $F=-\sum_{j\ge1}(1-\zeta_j)$ works.

Take a countable locally finite family of relatively compact
nested boxes as in Section~\ref{sec:initial}, including the finite
list of prescribed boxes. Such a cover is obtained by covering
successive compact shells of the exhaustion by finitely many
boxes inside slightly larger open shells. Use
\[
 f=F+\arctan w,\qquad w\in C^\infty(M).
\]
The open dense conditions of Lemma~\ref{lem:baire} hold for a
residual set of $w$ in the compact-open $C^\infty$ topology.
Indeed, each perturbation $f'$ used for density differs from $f$
only on a fixed compact subset of a chart. On this compact
set $f-F$ stays a positive distance from $\pm\pi/2$, so a sufficiently
small perturbation gives $w'=\tan(f'-F)$ arbitrarily close to $w$
and equal to $w$ off the compact set. Openness follows by continuity.
Apply Baire in this Fr\'echet space. Since $f-F$ is bounded, $f$
has compact superlevel sets.

The annular cutoffs of Lemma~\ref{lem:metric} can be chosen locally
finite, using finitely many in each covering box to cover $C$ in
the closure of its smaller box. For the supplementary cutoffs take
a locally finite partition of unity with compact supports subordinate
to the sets $\{\chi_i>0\}$ and open foliated product boxes avoiding
$C$. Keep only the terms assigned to the latter boxes as $\psi_j$. The sum of
these terms and the $\chi_i$ is everywhere positive. The union of
the supports of the $\dd\chi_i$ and the $\psi_j$ is closed by local
finiteness and misses $C$. Thus \eqref{eq:G0} and the shrinking of
$W$ for the prescribed boxes apply as before.

\emph{Variable width.}
Choose $\chi$, $D$ and $Y$ as in Lemma~\ref{lem:flat}, with the
closed support of $\chi$ contained in $W$. Choose a locally finite
family of smooth nonnegative compactly supported functions $\xi_j$
whose positive sets cover $D$ and whose supports avoid $C$.
One obtains them by refining the cover $\{M\setminus C,M\setminus D\}$
on all of $M$ and keeping the terms assigned to $M\setminus C$.
Scale each by a positive constant so that
$\|Y\xi_j\|_\infty\le2^{-j-1}$, $j\ge1$. Then $\delta=\sum_j\xi_j$
is positive on $D$, zero near $C$ and satisfies $|Y\delta|\le1/2$.

Put $B_\kappa=\frac32\|\kappa'\|_1+\frac12$. For each $i\ge1$
choose $0<\varepsilon_i\le2^{-i}$ so small that
\begin{equation}\label{eq:local}
 \varepsilon_i\bigl(B_\kappa/\delta(x)+|Y\chi(x)|\bigr)
 \le2^{-i-1}\qquad(x\in D\cap\supp\chi_i).
\end{equation}
This only involves a compact subset of $D$. Take $\theta_i$ as
before with section integral less than $\varepsilon_i$ and use
\eqref{eq:H} and \eqref{eq:J}. Only locally finitely many factors
differ from one. With $e(x)=\sum_{i:\,x\in\supp\chi_i}\varepsilon_i$
we obtain
\[
 |H(x,s)-s|\le e(x)\le1,\qquad |J(x)-f(x)|\le e(x).
\]
As before, $\dd g=0$ near $C$ and \eqref{eq:YJ} holds. At each
$x\in D$ the kernel $(1+zY\delta(x))\kappa(z)$ has integral one
and its $z$-derivative has $L^1$ norm at most $B_\kappa$.
Integration by parts therefore gives
\[
 |YJ(x)-1|\le e(x)B_\kappa/\delta(x).
\]
Summing \eqref{eq:local} over the indices contributing to $e(x)$
gives \eqref{eq:Yg}. Thus $g$ has no strict leafwise extrema, and
$|g-f|\le1$ ensures compact superlevel sets.

\emph{Scaling and completeness.}
Since $g\le f+1<\pi/2+1$, we can subtract a constant to make
$g\le0$. On each compact band
$K_n=\{-n-1\le g\le-n\}$, $n\ge0$, the proof of \eqref{eq:bound}
gives a finite constant $A_n\ge0$. Choose a smooth $\Phi$ with
$\Phi'\ge1$ everywhere and
\[
 \Phi'(s)\ge1+2A_n\qquad(-n-1\le s\le-n).
\]
One can add to one a locally finite sum of nonnegative smooth
bumps of the required heights on these intervals and integrate.
With $G=e^{-2\Phi(g)}G_0$ we have
$B^G_u=\Phi'(g)\grad g+B^0_u$. Section~\ref{sec:scale} applies
pointwise with $\lambda=\Phi'(g)$, proving all the asserted cone
and volume properties. Each positive semiorbit of a smooth field
in the cone stays in a compact superlevel set, so the continuation
theorem for ordinary differential equations gives forward
completeness.

Finally suppose a complete reference metric restricting to $b$ is
given. Use its orthogonal splitting and write $G_*$ for its quotient
metric. On $K_n$ choose a finite $c_n\le0$ with
$G_0\ge e^{2c_n}G_*$, taking $c_n=0$ on empty bands.
Impose also $\Phi(0)\le c_0$ and
$\Phi'\ge-c_n$ on $[-n,-n+1]$ for $n\ge1$, by the same bump
construction. Starting with $\Phi(0)\le c_0\le0$, induction gives
$\Phi(-n)\le\Phi(-n+1)+c_n\le c_n\le0$ for $n\ge1$.
Hence $\Phi(g)\le c_n$ on $K_n$ and $G\ge G_*$. The resulting
ambient metric dominates the complete reference metric and is
therefore complete.
\end{proof}

\end{document}